\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,microtype}
\usepackage[a4paper,hmargin=36mm,vmargin=31mm,headheight=15pt]{geometry}
\usepackage{xcolor}
\definecolor{ink}{RGB}{24,64,100}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
 bookmarksnumbered=true,breaklinks=true]{hyperref}
\hypersetup{pdfauthor={Armen Edigarian},pdftitle={Boundary extension of partial quasi-isometries for the Kobayashi distance}}
\newtheorem*{cor}{Corollary}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lem}[theorem]{Lemma}
\newcommand{\C}{\mathbb C}

\newcommand{\D}{\mathbb D}

\newcommand{\diam}{\operatorname{diam}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\title[Boundary extension of partial quasi-isometries]{Boundary extension of partial quasi-isometries\\ for the Kobayashi distance}
\author{Armen Edigarian}
\address{Institute of Mathematics, Jagiellonian University,
ul. Prof. S. \L{}ojasiewicza 6, 30-348 Krak\'ow, Poland}
\email{\href{mailto:armen.edigarian@uj.edu.pl}{armen.edigarian@uj.edu.pl}}

\urladdr{\href{https://orcid.org/0000-0003-1789-1287}{0000-0003-1789-1287}}
\date{}
\begin{document}
\begin{abstract}
Let $D\Subset\C^n$ and $G\Subset\C^m$ be pseudoconvex domains
with smooth boundaries of finite type. We prove that every partial
quasi-isometry of the Kobayashi distances extends continuously
to $\overline D$. We also give an estimate for the modulus of
continuity of the extension. In particular, if $n=m$, every
bi-Lipschitz mapping $F:D\to G$ with respect to these distances
is onto and extends to a homeomorphism of the closures.
\end{abstract}
\maketitle

\section{Introduction}

In his recent paper on the boundary behavior of quasi-isometries
Sarkar \cite{Sar} introduced the following class of mappings.
Let $D$ and $G$ be bounded domains in $\C^n$ and $\C^m$,
respectively. Denote by $k_D$ and $k_G$ their Kobayashi distances.
A mapping $F:D\to G$ is called a \emph{partial
$(\lambda,\kappa)$-quasi-isometry} with base point $o\in D$ if
\begin{align}
 k_G(F(z),F(z'))&\le\lambda k_D(z,z'),\qquad z,z'\in D,\label{lip}\\
 k_G(F(o),F(z))&\ge\frac1\lambda k_D(o,z)-\kappa,\qquad z\in D,
 \label{base}
\end{align}
where $\lambda\ge1$ and $\kappa\ge0$ (see \cite[Definition 2.8]{Sar}).
We use the normalization $k_{\D}(0,r)=\tanh^{-1}r$, $0\le r<1$,
where $\D$ is the unit disc in $\C$.

Put $\delta_D(z)=\operatorname{dist}(z,\partial D)$ and define
$\delta_G$ similarly. In the case of smoothly bounded pseudoconvex
domains of finite type, Sarkar's local extension theorem
\cite[Theorem 1.8]{Sar} gives H\"older continuity up to the
boundary provided that, for some $\beta>0$,
\begin{equation}\label{loggrowth}
 k_D(o,z)\ge\beta\log\frac1{\delta_D(z)}-C.
\end{equation}
The purpose of this paper is to prove continuous extension
without assuming \eqref{loggrowth}.

\begin{mainthm}\label{thm:A}
Let $D\Subset\C^n$ and $G\Subset\C^m$, $n,m\ge1$, be pseudoconvex
domains with $C^\infty$ boundaries of finite D'Angelo one-type.
Let $F:D\to G$ satisfy \eqref{lip} and \eqref{base} for some
$o\in D$, $\lambda\ge1$ and $\kappa\ge0$. Then $F$ extends
continuously to $\overline D$ and $F(\partial D)\subset\partial G$.
Moreover, there exist positive constants $A,c,C$ such that
\begin{equation}\label{mod}
 \|F(z)-F(z')\|\le C\exp\left\{-c\left(\log\log
                  \frac A{\|z-z'\|}\right)^2\right\}
\end{equation}
for $z,z'\in\overline D$, $0<\|z-z'\|$ sufficiently small.
\end{mainthm}

The lower estimate \eqref{base} is required only for distances from $o$. Even for $\lambda=1$ and $\kappa=0$ the
mapping need not be one-to-one. Indeed, the mapping
$\zeta\mapsto|\zeta|$ of $\D$ into itself satisfies \eqref{lip}
and \eqref{base} with $o=0$, since
\[
 k_\D(|\zeta|,|\xi|)
 =|k_\D(0,\zeta)-k_\D(0,\xi)|\le k_\D(\zeta,\xi).
\]

\begin{cor}
Let $D,G\Subset\C^n$ be as in Theorem~A. Suppose that $F:D\to G$
satisfies
\begin{equation}\label{bilip}
 \frac1\lambda k_D(z,z')\le k_G(F(z),F(z'))\le\lambda k_D(z,z'),
 \qquad z,z'\in D,
\end{equation}
for some $\lambda\ge1$. Then $F(D)=G$ and $F$ extends to a
homeomorphism of $\overline D$ onto $\overline G$. Both $F$ and
$F^{-1}$ satisfy \eqref{mod} on the respective closures.
\end{cor}

For strictly pseudoconvex domains the extension of continuous
rough quasi-isometries was obtained by Balogh and Bonk
\cite[Corollary 6.1]{BB}. In dimension two Fiacchi \cite{Fia}
proved that a smoothly bounded pseudoconvex domain of finite type
is Gromov hyperbolic for the Kobayashi distance and identified
its Gromov boundary with its Euclidean boundary. For the
bi-H\"older continuity of the induced boundary mapping see Liu,
Pu and Wang \cite[Theorem 1.2]{LPW}.

For mappings onto $G$ satisfying \eqref{bilip}, Sarkar
\cite[Theorem 1.3]{Sar} proved bi-H\"older continuity on the
closures under the additional assumption that the squeezing
functions of both domains are bounded away from zero. In dimension
two he obtained the same conclusion without this assumption
\cite[Theorem 6.2]{Sar}. In both cases one has \eqref{loggrowth}
on each of the two domains.

Let us indicate how \eqref{loggrowth} enters the proof of
extension. By \eqref{base} and the usual upper estimate for
$k_G(F(o),F(z))$, it implies
\[
 \delta_G(F(z))\le C\delta_D(z)^{2\beta/\lambda}.
\]
See \cite[Theorems 1.8 and 7.1]{Sar}. In place of
\eqref{loggrowth} we shall use the following estimate
from \cite[formula (2)]{CompVone},
\begin{equation}\label{lower}
 k_D(o,z)\ge c\left(\log\log\frac A{\delta_D(z)}\right)^2-C.
\end{equation}

To see the significance of the square in \eqref{lower}, let
$\nu_p$ be the inner unit normal to $\partial D$ at $p$ and put
$z_j=p+2^{-j}\nu_p$. The distances $k_D(z_j,z_{j+1})$ are
bounded. We shall see that \eqref{lower} and the estimate of Cho
\cite{Cho} in $G$ give
\[
 \|F(z_j)-F(z_{j+1})\|\le C\exp\{-c(\log j)^2\}
\]
for all sufficiently large $j$, uniformly in $p$. Had we used
only the first power of the iterated logarithm in \eqref{lower},
we would have obtained $Cj^{-c}$, with no assurance that $c>1$.
For this reason we include the proof of \eqref{lower}.

\section{A polynomial inequality}

The following elementary observation is the part of the proof
of \eqref{lower} which accounts for the square
(see \cite[Lemma 5.3]{CompVone}).

\begin{lem}\label{pol}
Let $P$ be a real polynomial in $x,y$ of degree at most $m$.
If $P\ge0$ and $\Delta P\le0$ in $\D$, then
\[
 |\nabla P(0)|\le C\,\frac{m+1}{\log(m+2)}P(0),
\]
where $C$ is an absolute constant.
\end{lem}
\begin{proof}
Put $\mu=-\Delta P$ and let $h$ be the harmonic extension of
$P|_{\partial\D}$ to $\D$. By Green's formula,
\[
 P(\zeta)=h(\zeta)+\frac1{2\pi}\int_{\D}
 \log\left|\frac{1-\bar w\zeta}{\zeta-w}\right|\mu(w)\,dA(w),
\]
where $dA$ denotes area measure. Since $h\ge0$, we have
$|\nabla h(0)|\le2h(0)\le2P(0)$. Hence
\begin{align}
 \frac1{2\pi}\int_\D\log\frac1{|w|}\,\mu(w)\,dA(w)&\le P(0),
 \label{mass}\\
 |\nabla P(0)|&\le 2P(0)+\frac1{2\pi}\int_\D
 \left(\frac1{|w|}-|w|\right)\mu(w)\,dA(w).\label{gradient}
\end{align}
In differentiating the potential we have used the local
integrability of the first derivatives of $\log|\zeta|$.

Put $R=1/4$. For $R\le |w|<1$ the integrand in \eqref{gradient}
is majorized by a constant times the integrand in \eqref{mass}.
It remains to estimate
\[
 I=\int_0^R M(s)\,ds,\qquad
 M(s)=\frac1{2\pi}\int_0^{2\pi}\mu(se^{i\theta})\,d\theta.
\]
We claim that
\[
 M(s)\le C(m+1)I,\qquad 0\le s\le R/2.
\]
Indeed, $M$ is an even polynomial. The trigonometric polynomial
$M(R\cos\theta)\sin^2\theta$ is nonnegative and of degree at
most $m+2$. Each of its Fourier coefficients is therefore bounded
in absolute value by its constant term
\[
 \frac{2}{\pi R}\int_0^R M(s)\sqrt{1-s^2/R^2}\,ds\le CI.
\]
Summing the Fourier series gives the claim.

Take $a=c/(m+1)$, with $c>0$ so small that $a<R/2$ and
$\int_0^a M(s)\,ds\le I/2$. Since $s\log(1/s)$ is increasing
on $(0,R)$, it follows from \eqref{mass} that
\[
 P(0)\ge\int_a^R s\log(1/s)M(s)\,ds
       \ge\frac12 a\log(1/a)I.
\]
This and \eqref{gradient} prove the lemma.
\end{proof}

\section{The distance to the boundary}

In this section $D$ is as in Theorem~A. Put $\delta=\delta_D$ and
$L(t)=\log(A/t)$, where $A$ is chosen so that $L(t)>e$ for
$0<t\le2\diam D$. The letters $c,C$ denote positive constants
which may change from one occurrence to the next.

For $z\in D$, $X\in\C^n$, let
\[
 \kappa_D(z;X)=\inf\{a>0:\ f\in\mathcal O(\D,D),\
                         f(0)=z,\ af'(0)=X\}.
\]
We shall use the estimate
\begin{equation}\label{cho}
 \kappa_D(z;X)\ge c\,\frac{\|X\|}{\delta(z)^\sigma}
\end{equation}
with some $0<\sigma\le1/2$. Recall that finite one-type at $p$
means that the quotients
$\nu_0(\rho\circ\gamma)/\nu_0(\gamma-p)$ are bounded as $\gamma$
runs through the nonconstant germs of holomorphic curves through
$p$, where $\rho$ is a defining function and $\nu_0$ denotes
order of vanishing \cite{DA}. At each such point \eqref{cho}
holds locally by Cho's theorem \cite{Cho} (see also
\cite[Result 2.5]{BZ}). For a proof independent of Catlin's
estimates see \cite[Proposition 3.1]{CompVtwo} and
\cite[Lemma 3.13 and Remark 3.14]{Sar}. A finite covering of
$\partial D$ gives \eqref{cho} near the boundary. On compact
subsets it follows from Cauchy's inequalities. In dimension one
one can also use an exterior tangent disc of fixed radius $R$ at
the point nearest to $z$. If $a$ is its centre, the mapping
$w\mapsto R/(w-a)$ of $D$ into $\D$ gives
\[
 \kappa_D(z;X)\ge\frac{R|X|}{(R+\delta(z))^2-R^2}.
\]

Let $\rho$ be the signed distance to $\partial D$, negative in
$D$, continued smoothly as a negative function to the rest of $D$.
We denote by $\mathcal L_\rho$ the Levi form of $\rho$.
Near $\partial D$ we have
\begin{equation}\label{levi}
 \mathcal L_\rho(z;X)\ge
 -C\big(\delta(z)\|X\|^2+|\partial\rho(z)X|\,\|X\|\big).
\end{equation}
Indeed, if $p$ is the point of $\partial D$ nearest to $z$, then
$\partial\rho(z)=\partial\rho(p)$ and the Levi matrices at $z$
and $p$ differ by $O(\delta(z))$. It suffices now to decompose
$X$ into its complex tangential and normal components at $p$ and
to use pseudoconvexity.

\begin{lem}\label{disc}
Let $f\in\mathcal O(\D,D)$, $f(0)=z$, $t=\delta(z)$ and
$u=-\rho\circ f$. There exist $a>0$ and $C>0$, independent of
$f$, such that for $t$ sufficiently small and $|\zeta|\le1/2$,
\[
 \|f(\zeta)-z\|+\|f'(\zeta)\|+\|f''(\zeta)\|\le Ct^a,
 \qquad \Delta u(\zeta)\le Ct^{1+a/2}.
\]
\end{lem}
\begin{proof}
By the theorem of Diederich and Forn\ae ss \cite{DF} there is
a positive function $b$ on $D$ such that $-b$ is plurisubharmonic
and $c\delta^\eta\le b\le C\delta^\eta$ for some $0<\eta<1$.
For completeness, put $\varphi=-\log\delta+B\|z\|^2$ near
$\partial D$. By \eqref{levi}, for $B$ sufficiently large,
\[
 \mathcal L_\varphi(z;X)\ge
 \|X\|^2+\frac{|\partial\rho(z)X|^2}{2\delta(z)^2}
 \ge\eta|\partial\varphi(z)X|^2
\]
if $\eta$ is small enough. Thus $-e^{-\eta\varphi}$ is
plurisubharmonic. Taking its maximum with $-\epsilon$ for small
$\epsilon>0$ and continuing by $-\epsilon$ gives $-b$.

We first show that for each $0<r<1$,
\begin{equation}\label{discdepth}
 c_r t L(t)^{-1/\eta}\le\delta(f(\zeta))
                  \le C_r t L(t)^{1/\eta},\qquad |\zeta|\le r.
\end{equation}
By Cauchy's inequalities $\delta(f(\zeta))\ge t/2$ for
$|\zeta|\le c_0t$, where $c_0>0$ is independent of $f$ and
$c_0\diam D<1/2$. Comparing the positive superharmonic function
$b\circ f$ on $c_0t<|\zeta|<1$ with
\[
 ct^\eta\,\frac{\log|\zeta|}{\log(c_0t)}
\]
we obtain the first inequality. This argument applies to every
centre $z\in D$. Interchanging $0$ and $\zeta$ by an automorphism
of $\D$ gives, with $s=\delta(f(\zeta))$,
$t\ge c_r sL(s)^{-1/\eta}$. If $s>t$, we have $L(s)<L(t)$,
which proves the second inequality.

Since $\kappa_D(f(\zeta);f'(\zeta))\le(1-|\zeta|^2)^{-1}$,
it follows from \eqref{cho} and \eqref{discdepth} that
$\|f'\|\le Ct^a$ on $|\zeta|\le3/4$, with $a=\sigma/2$.
Integration and Cauchy's inequalities give the first assertion.

On $|\zeta|\le3/4$ we have $u=\delta\circ f$ for small $t$.
All derivatives of $u$ of any fixed order are bounded there
uniformly in $f$. Choose an integer $m$ with $1/m<a/2$.
At a point $|\zeta|\le1/2$ apply Taylor's formula to
$\xi\mapsto u(\zeta+t^{1/m}\xi)$ on $|\xi|\le1$. The remainder
after terms of degree $m-1$ is $O(t)$. Estimating the coefficients
of the Taylor polynomial by its supremum on the unit disc gives
\[
 t^{1/m}|\nabla u(\zeta)|\le C_m(tL(t)^{1/\eta}+t).
\]
In particular $|\nabla u|\le Ct^{1-a/2}$. Now \eqref{levi} gives
\[
 \Delta u=-4\mathcal L_\rho(f;f')
 \le C\big(u\|f'\|^2+|\nabla u|\,\|f'\|\big)\le Ct^{1+a/2},
\]
as desired.
\end{proof}

\begin{prop}\label{prop}
For $z$ sufficiently close to $\partial D$ and $X\in\C^n$,
\begin{equation}\label{normal}
 \kappa_D(z;X)\ge c\,\frac{|\partial\rho(z)X|\log L(t)}{tL(t)},
 \qquad t=\delta(z).
\end{equation}
Consequently \eqref{lower} holds for each $o\in D$.
\end{prop}
\begin{proof}
Let $f,u,t$ be as in Lemma~\ref{disc}. We wish to apply
Lemma~\ref{pol} to $u$. For this it suffices to approximate $u$
on $|\zeta|\le1/4$, together with its derivatives of order at
most two, by a polynomial of degree $O(L(t))$ with error $O(t^2)$.

Let $T$ be the Taylor polynomial of $-\rho$ at $z$ of degree $m$,
where $(m+1)a>2$. The derivatives of order $j\le2$ of the
remainder at $w$ are $O(\|w-z\|^{m+1-j})$. Hence by the chain
rule and Lemma~\ref{disc},
\[
 \|u-T\circ f\|_{C^2(\tfrac14\overline{\D})}\le Ct^{(m+1)a}.
\]
Let $f_N$ be the Taylor polynomial of $f$ at zero of degree $N$.
By Cauchy's inequalities the $C^2$ norm of $f-f_N$ on the same
disc is at most $C2^{-N}$. Taking $N=\lceil B L(t)\rceil$ with
$B$ sufficiently large, we see that $Q=T\circ f_N$ has the required
properties. Moreover, $Q(0)=t$ and $\nabla Q(0)=\nabla u(0)$.

By Lemma~\ref{disc}, for a suitable constant $C_1$ the polynomial
\[
 P(\zeta)=Q(\zeta)+C_1t^{1+a/2}(1-|\zeta|^2)
\]
is nonnegative and superharmonic on $|\zeta|\le1/4$. Since
$P(0)\le2t$ for small $t$, Lemma~\ref{pol} applied to
$P(\zeta/4)$ gives
\[
 2|\partial\rho(z)f'(0)|=|\nabla P(0)|
        \le Ct\,\frac{L(t)}{\log L(t)}.
\]
This proves \eqref{normal}.

Take a smooth function $\chi$ on $[0,\infty)$ equal to one near
zero and supported in an interval on which \eqref{normal} holds.
Put $v(z)=\chi(t)(\log L(t))^2$. Since
$|d\delta(z)X|\le2|\partial\rho(z)X|$ near the boundary,
\eqref{normal} gives $|dv(z)X|\le C\kappa_D(z;X)$ there.
The same inequality holds on the remaining compact set by
\eqref{cho}. For each analytic disc $f$ in $D$ we thus have
\[
 |v(f(r))-v(f(0))|\le C\int_0^r\frac{ds}{1-s^2}
                      =Ck_\D(0,r).
\]
Summing over a chain of analytic discs and taking the infimum
we get $|v(z)-v(o)|\le Ck_D(o,z)$. This proves \eqref{lower}.
\end{proof}

\section{Proof of Theorem A}

Let $o$ be the point occurring in \eqref{base}. We have
\begin{equation}\label{upper}
 k_G(F(o),w)\le C+\frac12\log\frac1{\delta_G(w)},\qquad w\in G.
\end{equation}
Indeed, for $w$ near $\partial G$ take a ball of fixed radius
$R$ in $G$ tangent to $\partial G$ at the point nearest to $w$.
Its centre belongs to a fixed compact subset of $G$ and its
Kobayashi distance from $w$ in the ball is
$\frac12\log((2R-\delta_G(w))/\delta_G(w))$.

It follows at once from \eqref{base}, \eqref{lower} and
\eqref{upper} that $\delta_G(F(z))\to0$ as $\delta_D(z)\to0$.
We shall estimate $\delta_G$ along a chain of
analytic discs joining $F(z)$ to a nearby point $F(z')$.

Let $k_D(z,z')\le1$. If $w\in G$ and $k_G(F(z),w)\le2\lambda$,
then
\begin{align*}
 C+\frac12\log\frac1{\delta_G(w)}
 &\ge k_G(F(o),w)\\
 &\ge\frac1\lambda k_D(o,z)-\kappa-2\lambda\\
 &\ge c(\log L(\delta_D(z)))^2-C'.
\end{align*}
Thus, with $\sigma$ as in \eqref{cho} for $G$ and a suitable $b>0$,
\begin{equation}\label{depth}
 \delta_G(w)^\sigma\le C\omega(\delta_D(z)),\qquad
 \omega(t)=\exp\{-b(\log L(t))^2\}.
\end{equation}
We claim that
\begin{equation}\label{inc}
 \|F(z)-F(z')\|\le C\omega(\delta_D(z))\,k_D(z,z').
\end{equation}
We may assume $F(z)\ne F(z')$. By \eqref{lip} there is a chain
of analytic discs joining $F(z)$ to $F(z')$ for which the sum of
the Poincar\'e distances is less than $2\lambda k_D(z,z')$.
After a change of parameter in each disc we may assume that the
two distinguished points are $0$ and $r$, $0<r<1$. If $g$ is
one of the discs, then $k_G(F(z),g(s))\le2\lambda$ for
$0\le s\le r$. Hence by \eqref{cho} and \eqref{depth},
\[
 \|g'(s)\|\le C\delta_G(g(s))^\sigma
                   \kappa_G(g(s);g'(s))
       \le \frac{C\omega(\delta_D(z))}{1-s^2}.
\]
Integration over $[0,r]$ and summation give \eqref{inc}.

Let $d=\|z-z'\|$ be small and $t=\delta_D(z)\le\delta_D(z')$.
If $t\ge2d$, the ball $B(z,t)$ gives
\begin{equation}\label{ball}
 k_D(z,z')\le\tanh^{-1}(d/t)\le 2d/t.
\end{equation}
Consequently $\|F(z)-F(z')\|\le Cd\,\omega(t)/t\le C\omega(d)$.
Here we used the fact that $\omega(s)/s$ is decreasing for small
$s$, since $2b\log L(s)<L(s)$, and is bounded on each interval $[s_0,\diam D]$, $s_0>0$.

Suppose now that $t<2d$. Write $z=p+t\nu_p$ and
$z'=p'+t'\nu_{p'}$, where $t'=\delta_D(z')<3d$. Put
\[
 y=z+4d\nu_p,\qquad y'=z'+4d\nu_{p'}.
\]
Since $\|\nu_p-\nu_{p'}\|\le C\|p-p'\|\le C'd$, we have
$\|y-y'\|\le2d$ for small $d$. Moreover,
$\delta_D(y)=t+4d\ge4d$. By \eqref{ball} and \eqref{inc},
\[
 \|F(y)-F(y')\|\le C\omega(6d).
\]

It remains to estimate $\|F(y)-F(z)\|$ and $\|F(y')-F(z')\|$.
For $0<s\le s'\le2s$ sufficiently small the ball with centre
$p+s'\nu_p$ and radius $s'$ gives
\[
 k_D(p+s\nu_p,p+s'\nu_p)\le\tanh^{-1}(1/2)<1.
\]
By \eqref{inc} the distance between the images of these points
is at most $C\omega(s)$. Starting with $s=t$, double $s$ until
the next doubling would exceed $t+4d$, and take $t+4d$ for the
last value. Since $\omega$ is increasing and
$\omega(s)\log2\le\int_s^{2s}\omega(v)\,dv/v$, we obtain
\[
 \|F(y)-F(z)\|\le C\int_0^{12d}\omega(v)\,\frac{dv}{v}.
\]
The same argument for $z'$ gives the integral up to $14d$.
Since $\omega(6d)\log2\le\int_{6d}^{12d}\omega(v)\,dv/v$,
we obtain
\begin{align*}
 \|F(z)-F(z')\|
 &\le C\int_0^{14d}\omega(v)\,\frac{dv}{v}\\
 &= C\int_{\log L(14d)}^\infty e^{-bu^2+u}\,du
 \le C'\exp\{-c(\log L(d))^2\}.
\end{align*}
Indeed, for $0<c<b'<b$ the integrand is at most $e^{-b'u^2}$
for large $u$, and $\log L(14d)/\log L(d)$ tends to one as
$d\to0$.

This proves \eqref{mod} in $D$. By uniform continuity $F$ has a
unique continuous extension to $\overline D$, and \eqref{mod}
holds on $\overline D$ by passage to the limit. Since
$\delta_G(F(z))\to0$ as $z$ tends to $\partial D$, the extension
maps $\partial D$ into $\partial G$.\hfill$\square$

\newpage
\begin{proof}[Proof of the corollary]
By Theorem~A, $F$ extends continuously to $\overline D$ and
maps $\partial D$ into $\partial G$. Hence
$F(D)=F(\overline D)\cap G$ is relatively closed in $G$.
By \eqref{bilip}, $F$ is one-to-one. Since the dimensions
are equal, invariance of domain implies that $F(D)$ is open
in $G$. Thus $F(D)=G$.

Now $F^{-1}$ satisfies \eqref{bilip} with $D$ and $G$ interchanged.
Applying Theorem~A to $F^{-1}$ we obtain the asserted estimate
for the inverse. The two extensions are inverse to each other
by continuity.
\end{proof}


\begin{thebibliography}{99}
\bibitem{BB}
Z.~M.~Balogh and M.~Bonk,
\emph{Gromov hyperbolicity and the Kobayashi metric on strictly
pseudoconvex domains},
Comment. Math. Helv. \textbf{75} (2000), 504--533.
\href{https://doi.org/10.1007/s000140050138}{doi:10.1007/s000140050138}.

\bibitem{BZ}
G.~Bharali and A.~Zimmer,
\emph{Goldilocks domains, a weak notion of visibility, and applications},
Adv. Math. \textbf{310} (2017), 377--425.
\href{https://doi.org/10.1016/j.aim.2017.02.005}{doi:10.1016/j.aim.2017.02.005}.

\bibitem{Cho} S.~Cho,
\emph{A lower bound on the Kobayashi metric near a point of finite type in $\C^n$},
J. Geom. Anal. \textbf{2} (1992), 317--325.
\href{https://doi.org/10.1007/BF02934584}{doi:10.1007/BF02934584}.

\bibitem{DA} J.~P.~D'Angelo,
\emph{Real hypersurfaces, orders of contact, and applications},
Ann. of Math. (2) \textbf{115} (1982), 615--637.

\bibitem{DF} K.~Diederich and J.~E.~Forn\ae ss,
\emph{Pseudoconvex domains: bounded strictly plurisubharmonic exhaustion functions},
Invent. Math. \textbf{39} (1977), 129--141.

\bibitem{CompVone} A.~Edigarian,
\emph{A smoothly bounded pseudoconvex domain with incomplete Kobayashi distance},
first version, 20 October 2026, \arxiv{2610.28833v1}.
See equation (2), Lemma 5.3 and Proposition 5.4.

\bibitem{CompVtwo} A.~Edigarian,
\emph{Kobayashi completeness of pseudoconvex domains: finite type and a smooth counterexample},
second version, 25 October 2026, \arxiv{2610.28833v2}.

\bibitem{Fia} M.~Fiacchi,
\emph{Gromov hyperbolicity of pseudoconvex finite type domains in $\C^2$},
Math. Ann. \textbf{382} (2022), 37--68. \arxiv{2004.09232}.

\bibitem{LPW}
J.~Liu, X.~Pu and H.~Wang,
\emph{Bi-H\"older extensions of quasi-isometries on pseudoconvex
domains of finite type in $\mathbb C^2$},
J. Geom. Anal. \textbf{33} (2023), Paper No.~152.
\href{https://doi.org/10.1007/s12220-023-01204-1}{doi:10.1007/s12220-023-01204-1}.

\bibitem{Sar}
A.~D.~Sarkar,
\emph{Bi-H\"older extensions of quasi-isometries of invariant metrics},
preprint (2026), \href{https://arxiv.org/abs/2612.33183}{arXiv:2612.33183}.
\end{thebibliography}
\end{document}